\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Hyperperfect Numbers with Few Prime Divisors},
 pdfsubject={Number theory},pdflang={en},bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\let\basecite\cite
\renewcommand{\cite}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\basecite{#1}}}
\begin{document}
\pdfbookmark[0]{Hyperperfect Numbers with Few Prime Divisors}{title}
\begin{center}
\vspace*{6pt}
{\fontsize{18}{22}\selectfont Hyperperfect Numbers with Few Prime Divisors\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\large\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}

\begin{abstract}
If a hyperperfect number has exactly two distinct prime divisors, the larger one occurs to the first power. This settles the two-prime case of Minoli's question and completes te Riele's classification by excluding the remaining case \(x^2y^2\). We prove the result for a whole interval of equations \(K\sigma(n)=(K+1)n+t-1\), with \(0\le t\le 2K\). At \(t=0\) a Vieta descent gives all solutions of the form \(x^2y\) with \(x<y\) prime. We find a counterexample to the two-prime case of Shnoudi's squarefreeness conjecture that simultaneously minimizes \(K\) and \(n\). A second use of the descent shows that an exception to the classical family of \(2\)-hyperperfect numbers needs at least four distinct prime divisors, a bound attained by Violette's example. We also give explicit size bounds for larger prime supports. The proofs are formalized in Lean~4.
\end{abstract}

\section{Introduction}

Write \(\sigma(n)=\sum_{d\mid n}d\). Minoli and Bear\cite{MB} called an integer \(n>1\) \emph{\(k\)-hyperperfect} if
\[
 n=1+k\bigl(\sigma(n)-n-1\bigr)
\]
for a positive integer \(k\). For \(k=1\) these are the perfect numbers. Early examples all had two distinct prime divisors, with the larger prime occurring just once. Which of these two features is forced by the equation?

Minoli\cite{Min} raised the question after Definition~3 and again in Section~3 (p.~645), calling a hyperperfect number \emph{linear} if it has the form \(x^a y\) with primes \(x<y\). Te Riele\cite{three} soon constructed numbers with three distinct prime factors. The question for exactly two primes survived. In 1984 te Riele\cite{te} classified the numbers \(x^a y\) and singled out the obstacle on p.~51. Could both primes repeat?

The last case to consider is deceptively small. Yu\cite{Yu,Yu2} showed that if both exponents exceed one, then both equal two. For odd \(k>1\) parity already excludes squares, and the two-prime case of McCranie's conjecture\cite{Mc} is also handled in Manelius's Lean reduction.\cite{Man} For even \(k\), parity leaves \(x^2y^2\) untouched. We exclude it by putting incompatible upper and lower bounds on the square of a single positive integer.

The extra flexibility of a variable constant is useful even for ordinary hyperperfect numbers. Dividing out a prime power can change the coefficient of \(\sigma\) while leaving the constant fixed. Accordingly, we study
\begin{equation}\label{eq:main}
 K\sigma(n)=(K+1)n+t-1,\qquad K\ge1,\quad 0\le t\le 2K,
\end{equation}
where all parameters are integers and \(n>1\). The cases \(t=0,K,2K\) are the almost, ordinary and quasi \(K\)-hyperperfect equations, respectively.\cite{Das} Write \(L=K+1\). For example, if \(3^{r-1}\parallel n\) in the equation \(2\sigma(n)=3n+1\), the remaining factor satisfies \eqref{eq:main} with \(L=3^r\) and \(t=2\).

\begin{theorem}[Two prime divisors]\label{thm:pair}
Let \(x<y\) be primes and \(a,b\) positive integers. Then \(n=x^ay^b\) satisfies \eqref{eq:main} if and only if \(b=1\) and one of the following holds.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item \(a=1\) and \((x-K)(y-K)=K^2+K+1-t\).
\item \(a\ge2\), \(x=L\) and \(y=x^{a+1}-t\).
\item \(a=2\), \(1\le u=x-L<L\), and for some integer \(2\le h\le K\),
\begin{equation}\label{eq:branch}
 h\bigl(1+u(x+1)\bigr)=KL+u(t-1),\qquad y=L-t+h(x+1).
\end{equation}
\end{enumerate}
\end{theorem}

At fixed \(K,t\), only (ii) can give an unbounded search. In (i) one need only factor a fixed positive integer. In (iii) the first equality determines \(h\) once \(u\) is chosen. For instance, \(K=4,\ t=8,\ u=h=2\) gives \(4\sigma(7^2\cdot13)=5\cdot637+7\).

There are two quite different uses of (iii). At \(t=0\) it asks for primes on a family of conics. Shnoudi\cite{Shn} obtained the exponent reduction and a divisibility test and, after Theorem~6.4, isolated the question of simultaneous primality. In Section~\ref{sec:least} we describe all such prime points by a recurrence and prove that the first one minimizes both \(K\) and \(n\).

At \(t=2\) a related conic arises upon removing a power of three from a \(2\)-hyperperfect number. This time every candidate fails. Write \(\omega(n)\) for the number of distinct prime divisors and \(\Omega(n)\) for their number with multiplicity.

\begin{theorem}[Index two]\label{thm:index}
For \(n>1\), the conditions \(2\sigma(n)=3n+1\) and \(\omega(n)\le3\) hold together if and only if
\[
 n=3^{r-1}(3^r-2),\qquad r\ge2,\quad 3^r-2\ \text{prime}.
\]
The least possible \(\omega(n)\) for a \(2\)-hyperperfect number outside this family is four.
\end{theorem}

Minoli and Bear\cite{MB} gave the family in Theorem~4 and conjectured its exhaustiveness in Conjecture~2. Minoli's Theorem~5 and Corollary~1\cite{Min} established the converse for two prime divisors. Violette\cite{Violette} found an exception with four distinct prime factors in 2026. Theorem~\ref{thm:index} shows that three cannot suffice.

Section~\ref{sec:bounds} returns to \eqref{eq:main} with no restriction on the number of primes. We obtain an explicit bound in terms of \(K\) and \(\omega(n)\) unless \(K+1\) is a prime dividing \(n\). Removing its full power gives a bound for what remains. The same argument treats the almost case, where the ratio \(\sigma(n)/n\) falls just short of the required threshold.

\section{Why two primes cannot both repeat}\label{sec:class}

The exponents enter through the geometric sums
\[
 A=1+x+\cdots+x^{a-1},\qquad B=1+y+\cdots+y^{b-1}.
\]
We use the same substitution as in Shnoudi's treatment of the almost case.\cite{Shn}

\paragraph{A positive integer defect.}

First, \(x,y>K\). Indeed, if \(z\) is a proper divisor of \(n\), the divisors \((n/z)e\) with \(e\mid z\) omit 1 and at least one of \(x,y\). Hence
\[
 K(n/z)\sigma(z)\le K(\sigma(n)-3)<Ln.
\]
Take \(z=x,y\). Write \(x=L+u,\ y=L+v\), so \(0\le u<v\), and put \(d=KL-uv\). Using \(x^a=1+(x-1)A\) and \(\sigma(x^a)=1+xA\), and similarly for \(y\), we obtain the equivalent identities
\begin{equation}\label{eq:balance}
 dAB=uA+vB+t,\qquad (dA-v)B=uA+t .
\end{equation}
In particular \(d>0\). If \(u=t=0\), then \(v=KLA\), whence \(y=L+KLA=x^{a+1}\), impossible. Thus \(g=dA-v\) is a positive integer.

\begin{lemma}\label{lem:short}
If \(a,b\ge2\), then \(u>0\) and \(a=b=2\).
\end{lemma}
\begin{proof}
If \(u=0\), then \(0<gB=t\le2K<2B\). This forces \(g=1\) and \(B\ge y+1=L+KLA>2K\), a contradiction. Hence \(1\le u<v\).

Since \(d\ge1\), subtracting the two linear terms in \eqref{eq:balance} gives
\[
 (A-v)(B-u)\le uv+t<K(K+3).
\]
Now \(B-u\ge K+3\) and \(v<KL\), so \(A<v+K<K(K+2)<x^2\). In the other direction,
\[
 B\le uA+t<uv+uK+2K<K(K+3)+uK<y^2,
\]
where \(y\ge K+u+2\). A third term in either geometric sum would violate one of these inequalities.
\end{proof}

\begin{lemma}\label{lem:square}
For \(a=b=2\), equation \eqref{eq:balance} would force
\[
 3K+1-t\le d^2\le K .
\]
\end{lemma}
\begin{proof}
Here \(A=x+1<B=y+1\). From \(gB=uA+t\) and \(t<2B\) we get \(g\le u+1\). Also \(v=B-K-2\le uA+K-2\). Adding gives \(dA=v+g<(u+1)A\), so \(d\le u\). Since \(u^2< KL\), we have \(u\le K\), and therefore
\[
 duA=uv+ug\le KL-d+u(u+1)<(K+1)A.
\]
Integrality now gives \(d^2\le du\le K\).

For the reverse inequality keep track of the sum \(S=x+y\) and product \(P=xy\). The definition of \(d\) and \eqref{eq:balance} give
\[
 P=L(S-1)-d,\qquad d(P+S+1)=S^2-2P-KS-2L+t.
\]
Eliminating \(P\) yields
\begin{equation}\label{eq:collision}
 S\bigl((d+3)K+2d+2-S\bigr)=d(K+d+2)+t.
\end{equation}
Both factors on the left are positive integers. Their product is at least their sum minus one, so \(d(K+d+2)+t\ge(d+3)K+2d+1\).
\end{proof}

The bounds contradict one another even at \(t=2K\). In the variable \(S-1\), the quadratic relation \eqref{eq:collision} also occurs in Shnoudi's proof for \(t=0\) and in Ekambaram's analysis of a positive deficit.\cite{Shn,Ek} The estimate \(d^2\le K\) lets us use the same comparison throughout the interval.

\paragraph{The prime that repeats.}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Lemmas~\ref{lem:short} and~\ref{lem:square} leave at least one exponent equal to one. When both are one, expansion gives (i). Otherwise, temporarily call the repeated prime \(x\), without assuming it is smaller, and take \(a\ge2,\ b=1\). With \(u=x-L,\ v=y-L\) as before, \eqref{eq:balance} is equivalent to
\begin{equation}\label{eq:h}
 h=d-u,\qquad hA=v+t,\qquad h(1+uA)=KL+u(t-1).
\end{equation}
Here \(v=t=0\) is impossible by the earlier prime-power argument with \(x,y\) interchanged. Thus \(h\ge1\). For \(u=0\) we obtain \(h=KL\) and \(y=x^{a+1}-t\).

If \(u>0\), then \(uv<KL\) gives
\[
 hA=v+t<KL/u+2K\le K(K+3)<x^2 .
\]
Consequently \(a=2\), \(A=x+1\ge K+3\) and \(h\le K\). If \(h=1\), then \(u(v+1)=KL-1\) is odd. For \(K\ge2\), the primes \(x,y\) are odd, so \(u\) and \(v\) have the same parity, a contradiction. For \(K=1\) we would have \(u=1,v=0\), hence \(t=A=4\).

In both branches \(h\ge2\), which gives \(y=L-t+hA\ge1-K+2(x+1)>x\). When \(u>0\), the last equality in \eqref{eq:h} implies \(u(2u+5)<KL\), so \(u<L\). Conversely, in (ii) take \(h=KL\), and in (iii) use the displayed \(h\). In either case \(v=hA-t\) and the last equality in \eqref{eq:h} give \(d=h+u\), proving \eqref{eq:balance}.
\end{proof}

\begin{corollary}\label{cor:ordinary}
For \(k\ge1\), primes \(x<y\) and positive integers \(a,b\), the number \(x^a y^b\) is \(k\)-hyperperfect if and only if \(b=1\) and one of the following holds.
\[
\begin{array}{lll}
 a=1, & (x-k)(y-k)=k^2+1,\\
 a\ge2, & x=k+1, & y=x^{a+1}-k,\\
 a=2, & 2x=3k+1, & y=2x+3.
\end{array}
\]
\end{corollary}
\begin{proof}
Set \(t=K=k\). In (iii) the first equality in \eqref{eq:branch} becomes \(h+hu(x+1)=2+(k-1)(x+1)\). Reducing modulo \(x+1\) gives \(h=2\), hence \(2u=k-1\) and the stated formulas. Conversely the last line gives \(u=(k-1)/2\). If \(k>1\), this is case (iii) with \(h=2\). For \(k=1\) it gives \(x=2,\ y=7\), already in (ii).
\end{proof}

Thus te Riele's list for a prime power times a prime\cite{te} accounts for every two-prime solution. The conclusion makes no assertion that the last line exhausts \emph{all} solutions for odd \(k>1\), as conjectured by McCranie.\cite{Mc}

\begin{corollary}\label{cor:reduce}
At \(t=0\) or \(2K\), a two-prime solution requires \(K\) even. Let \(n\) be an ordinary \(k\)-hyperperfect number with three distinct prime divisors.
\begin{enumerate}
\item If \(p=k+1\) is prime and \(p^e\parallel n\) with \(e\ge1\), then \(n/p^e=x^a y\) for primes \(x<y\) satisfying \textup{(i)} or \textup{(iii)} of Theorem~\ref{thm:pair} with \(K=p^{e+1}-1,\ t=k\). Conversely, any such \(x^a y\) coprime to \(p\) gives a solution upon multiplication by \(p^e\).
\item If \(k>1\) is odd and \(p=k+2\) is prime, then \(p\parallel n\) is impossible.
\end{enumerate}
\end{corollary}
\begin{proof}
The simple factor \(y\) is odd, so \(\sigma(n)\) is even in Theorem~\ref{thm:pair}. Thus odd \(K\) forces odd \(t\). For the first reduction, use \(k\sigma(p^e)=p^{e+1}-1\) and note that \(p^{e+1}\) is composite. For the second, suppose \(p\parallel n\) and put \(m=n/p\). Divide by two to get \eqref{eq:main} for \(m\) with \(K=k(k+3)/2,\ t=(k+1)/2\). But \(n\) is odd since each prime divisor exceeds \(k\) by the proper-divisor argument above. Then \(k\sigma(n)=(k+1)(n+1)-2\equiv2\pmod4\). As \(p+1\) is even, \(\sigma(m)\) is odd, contradicting the simple larger prime of \(m\).
\end{proof}

\section{The least nonsquarefree solution on two primes}\label{sec:least}

For \(t=0\) put \(N=L\). Then
\begin{equation}\label{eq:almost}
 (N-1)\sigma(n)=Nn-1 .
\end{equation}
These are the auxiliary integers used by te Riele\cite{te} to construct hyperperfect numbers. Shnoudi's Conjecture~11.4\cite{Shn} asks for squarefreeness outside the prime powers. The general assertion already fails in older data. For example, entry 3156 of Johnson's table for OEIS A059047\cite{John} is
\[
 28689343543=7^3\cdot2593\cdot32257,\qquad N=7.
\]
Such examples do not address the two-prime question on p.~9 of Shnoudi's report. Here (ii) would give \(y=x^{a+1}\), so only \(x^2y\) could violate squarefreeness. Both primes must exceed \(N\).

\begin{theorem}\label{thm:min}
Among solutions of \eqref{eq:almost} with \(n=x^2y\), \(x<y\) prime and \(N\ge2\), the same triple uniquely minimizes both \(N\) and \(n\). It is
\begin{equation}\label{eq:point}
\begin{aligned}
 N_*&=968118833393087505067,\\
 x_*&=968139874423142282879,\\
 y_*&=44545083741042169522813867.
\end{aligned}
\end{equation}
\end{theorem}

Here \(N_*\) is odd and \(x_*^2y_*\) is not a square. Shnoudi's Conjecture~SQ for squares with more than one prime divisor and the classical almost perfect number problem both remain open.

\paragraph{Two conics and one descent.}
To see where such a large first solution comes from, make the change of variables
\[
 H=h+2,\qquad w=(h+1)u+2-L
\]
in \eqref{eq:branch}. The first equality becomes
\begin{equation}\label{eq:conic}
 F_t(u,w)=u^2-Huw+(2+t)u+w^2-3w+2-h=0 .
\end{equation}
We keep \(t=2\) in the next lemma for the index-two application.

\begin{lemma}\label{lem:descent}
Let \(t\in\{0,2\}\), \(h\ge2\), and \(u,w\) be integers satisfying \eqref{eq:conic}. Then \(uw\ge0\). From a positive pair, replacing the larger coordinate by the other root,
\[
 u\longmapsto Hw-(2+t)-u\quad\text{or}\quad w\longmapsto Hu+3-w,
\]
gives a nonnegative coordinate strictly smaller than the unchanged one. The replacements alternate and terminate on an axis.
\end{lemma}
\begin{proof}
For \(u>0>w\), write \(F_t=(u-w)^2+(2+t)u-3w+2-h(uw+1)>0\). For \(u<0<w\), put \(s=w-u\). If \(s=2\), the value at \((-1,1)\) is \(1-t\ne0\). For \(s\ge3\) we have \(uw\le-2\) and \(F_t\ge s^2-4s+w+2+h>0\).

Now \(F_t(v,v)=-hv^2+(t-1)v+2-h<0\) for \(v\ge1\). Thus the unchanged coordinate lies strictly between the two roots. The new root is integral by the displayed formulas and nonnegative by the sign assertion. The maximum decreases at each step.
\end{proof}

\begin{theorem}[Parametrization]\label{thm:orbit}
For integers \(b\ge3\) set \(h=(b-1)(b-2)\), \(H=h+2\), and define
\begin{equation}\label{eq:orbit}
\begin{aligned}
 (u_0,w_0)&=(Hb-2,b),\\
 w_{j+1}&=Hu_j+3-w_j,\qquad u_{j+1}=Hw_{j+1}-2-u_j .
\end{aligned}
\end{equation}
At each \(j\ge0\) put
\begin{equation}\label{eq:read}
 N=(h+1)u_j+2-w_j,\quad X=N+u_j,\quad Y=N+h(X+1).
\end{equation}
Retain a pair if \(X,Y\) are prime. These give every triple \((N,x,y)\) in Theorem~\ref{thm:min} exactly once, with \(x=X,\ y=Y\). Necessarily \(b+j\) is odd and \(3\nmid j\).
\end{theorem}

\begin{proof}
Take a solution and use \eqref{eq:branch} with \(t=0,\ L=N\). We have \(u>0\), so \(w\ge0\) by Lemma~\ref{lem:descent}. Also
\[
 (u-w)(N+u+1)=(N-1)u+h-2>0 .
\]
Hence the descent starts with \(u>w\). If it ends at \((a,0)\), \(a>0\), then \(h=(a+1)^2+1\). Modulo \(a+1\) both reflections preserve \((u,w)\equiv(-1,0)\), since \(H\equiv3\). It follows that \(N\equiv0,\ x\equiv-1,\ y\equiv0\), impossible because \(1<a+1<h<y\).

The other endpoint is \((0,b)\), \(b>0\), with \(h=(b-1)(b-2)\), hence \(b\ge3\). Reversing the last reflection gives \((Hb-2,b)\). Since \(u>w\) at the start of descent, the remaining reflections in reverse order occur in pairs, exactly as in \eqref{eq:orbit}.

Conversely \((0,b)\) lies on the conic. Starting from it, the reflections in reverse order strictly increase the larger coordinate since \(H\ge4\). Thus \(u_j>w_j>0\) and \(2\le N<X<Y\). Reversing the substitution gives the first equality of \eqref{eq:branch}. Together with \(Y=N+h(X+1)\) this implies \eqref{eq:almost} whenever \(X,Y\) are prime, by the identities in \eqref{eq:h}. The triple recovers \(h=(Y-N)/(X+1)\) and \(u_j=X-N\). Since \(h\) determines \(b\) and \(u_j\) increases strictly, the parameters are unique.

Finally \(h\) is even, so \(u_j\) is even and \(w_j\equiv b+j\pmod2\). Thus odd \(X\) forces odd \(b+j\). Modulo \(h+1\) the step in \eqref{eq:orbit} sends \((u,w)\) to \((1-w,u+3-w)\). Its cube is the identity. At a multiple of three we have \((u,w)\equiv(b-2,b)\), so \(h+1\mid X\), whereas \(1<h+1<X\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:min}]
At \(b=216\) we get \(h=46010\) and
\[
 (u_1,w_1)=(21041030054777812,457294402867).
\]
Formula \eqref{eq:read} gives \eqref{eq:point}. Appendix~\ref{sec:cert} certifies both primes.

It remains to check a small rectangle of parameters with one corner cut off. Write \(a\) for the larger coordinate and \(g\) for its excess over the other. Each successive reflection sends
\[
 (a,g)\longmapsto\bigl((h+1)a+g+r,\ ha+g+r\bigr)
\]
with \(r=3,-2\) alternately. Both entries increase with \(a,g,h\) and exceed the corresponding old entries since \(a\ge2\). The starting values \(Hb-2,(H-1)b-2\) increase with \(b\). Thus \(N=hu_j+(u_j-w_j)+2\), \(X\), and \(Y\) increase in both parameters.

Write \(n_*=x_*^2y_*\). Already at \((b,j)=(3,19)\) both \(N>N_*\) and \(X^2Y>n_*\). For each admissible \(j<19\), start at \(b=3+(j\bmod2)\) and increase \(b\) by two until both strict inequalities hold. The counts before stopping are
\[
\begin{array}{c|rrrrrrrrrrrr}
 j&1&2&4&5&7&8&10&11&13&14&16&17\\ \hline
 \text{pairs}&107&22&5&3&1&2&1&1&0&1&1&0.
\end{array}
\]
Of these 144 pairs, 143 give a proper factor of \(X\) or \(Y\). Appendix~\ref{sec:cert} gives the exact check. The remaining pair is \((216,1)\).
\end{proof}

\section{Index two}\label{sec:index}

At index two, bounds on \(\sigma(n)/n\) and congruences force any solution with three distinct prime divisors to be a multiple of \(3\). Removing the full power of \(3\) leads to the conic \(F_2=0\). The two root exchanges, taken together, give a cycle of length three modulo \(h+1\).

\begin{lemma}\label{lem:nothree}
For primes \(5\le x<y<q\) and positive integers \(a,b,c\), the number \(n=x^ay^bq^c\) cannot satisfy \(2\sigma(n)=3n+1\).
\end{lemma}

\begin{proof}
Suppose \(2\sigma(n)=3n+1\). Since \(n\) is odd, pairing complementary divisors shows that \(\sigma(n)\) is odd exactly when \(n\) is a square. An odd square would give \(2\equiv0\pmod4\) in the equation. Thus \(n\) is a nonsquare and \(n\equiv1\pmod4\). Also \(3\nmid\sigma(n)\). For \(p^e\parallel n\), summing \(1+p+\cdots+p^e\) modulo \(3\) shows that \(e\) is even if \(p\equiv-1\pmod3\), and \(e\not\equiv2\pmod3\) if \(p\equiv1\pmod3\).

Write \(I(d)=\sigma(d)/d=\sum_{s\mid d}1/s\). For \(d\mid n\) we have
\[
 I(d)\le I(n)=\frac32+\frac1{2n}\le\frac32+\frac1{2d},
 \qquad I(n)<\prod_{p\mid n}\frac{p}{p-1}.
\]
The middle prime must be \(y=7\), since otherwise \(I(n)<(5/4)(11/10)(13/12)<3/2\). This forces \(x=5\). As \((5/4)(7/6)(36/35)=3/2\), we have \(11\le q<36\).

The exponent \(a\) is even. If \(c\) were even, then \(n\equiv1\pmod4\) would force \(b\) even too. Hence \(c\) is odd and \(q\equiv1\pmod3\), leaving \(13,19,31\). Now \(7^bq\equiv1\pmod4\). For \(q=13\) this makes \(b\) even, hence at least \(4\) since \(b\ne2\). For \(q=19,31\) it makes \(b\) odd.

For \(d\mid n\) the bound on \(I(d)\) gives \(2\sigma(d)-3d-1\le0\), excluding all four entries in the first row.
\[
\begin{array}{c r r r r}
d & 5^2\cdot7^4\cdot13 & 5^2\cdot7^3\cdot19 & 5^4\cdot7\cdot19 & 5^4\cdot7^3\cdot31\\
\midrule
2\sigma(d)-3d-1 & 90292 & 7224 & 544 & 56724
\end{array}
\]
This rules out \(13\). For \(19\) only \(a=2\), \(b=1\) remain, giving \(I(n)<(31/25)(8/7)(19/18)<3/2\). For \(31\) either \(b=1\) or \(a=2\), so
\[
 I(n)<\max\left\{\frac54\cdot\frac87\cdot\frac{31}{30},
 \frac{31}{25}\cdot\frac76\cdot\frac{31}{30}\right\}<\frac32.\qedhere
\]
\end{proof}

When \(3^{r-1}\parallel n\), the remaining factor satisfies~\eqref{eq:main} with \(L=3^r\) and \(t=2\). We first exclude case~(iii) of Theorem~\ref{thm:pair} under the congruence imposed by \(3\nmid\sigma(n)\).

\begin{lemma}\label{lem:obstruction}
Let \(L=3^r\) for an integer \(r\ge2\). Let \(h,u\) be integers with \(2\le h<L\), \(u>0\) even and \(u\equiv-1\pmod3\). No prime \(y>L\) satisfies
\[
 h\bigl(1+u(L+u+1)\bigr)=L(L-1)+u,\qquad y=L-2+h(L+u+1).
\]
\end{lemma}

\begin{proof}
Suppose such a prime exists. Put \(M=h+1\). Adding \(1+u(L+u+1)\) to both sides of the first equation gives
\begin{equation}\label{eq:indexcancel}
 M\bigl(1+u(L+u+1)\bigr)=L(L+u-1)+(u+1)^2.
\end{equation}
Thus \(9\mid M\), since \(9\mid L\), \(3\mid u+1\) and the second factor on the left is \(1\) modulo \(3\).

Put \(w=Mu+2-L\) and \(H=h+2\). Substitution gives \(F_2(u,w)=0\), so \(w\ge0\) by Lemma~\ref{lem:descent}. Moreover,
\[
 (u-w)(L+u+1)=u(L-3)+h-2>0.
\]
Hence \(w<u\), or equivalently \(hu<L-2\), which also gives \(M<L\).

Apply the descent of Lemma~\ref{lem:descent}. At a point \((0,v)\) we would have \(M=v^2-3v+3\). Reducing modulo \(3\) forces \(3\mid v\), giving \(M\equiv3\pmod9\). The terminal point is therefore \((z-2,0)\) with \(z\ge3\) and \(M=z^2-1\).

Since \(u>w\), any nonempty descent starts by changing \(u\), alternates and ends by changing \(w\). Reversing it recovers the original pair by iterating
\[
 w'=Hu+3-w,\qquad u'=Hw'-4-u.
\]
As \(H\equiv1\pmod M\), the map reduces to \((u,w)\mapsto(-w-1,u+3-w)\). Its orbit modulo \(M\) is
\[
 (z-2,0)\longmapsto(-1,z+1)\longmapsto(-z-2,1-z)\longmapsto(z-2,0).
\]
For the original pair \(w\equiv2\pmod3\), excluding the first residue pair. The third gives \(z-1\mid u+3\), hence \(z-1\mid y\) since \(y=M(L+u+1)-(u+3)\). This contradicts \(1<z-1<M<L<y\) and primality.

In the middle pair write \(u+1=Mj\). Then~\eqref{eq:indexcancel} becomes
\[
 M\bigl(1+u(L+u+1)-j(u+1)\bigr)=L(L+u-1).
\]
The factor in parentheses is \(1\) modulo \(3\), so \(L=3^r\) divides \(M\), contrary to \(0<M<L\).
\end{proof}

\begin{lemma}\label{lem:threeprimes}
No \(2\)-hyperperfect number has exactly three distinct prime divisors.
\end{lemma}

\begin{proof}
Suppose \(2\sigma(n)=3n+1\) and \(\omega(n)=3\). The equation makes \(n\) odd, so Lemma~\ref{lem:nothree} forces \(3\mid n\). Write \(n=3^{r-1}m\) with \(r\ge2\) and \(m=x^ay^b\) for primes \(3<x<y\). By multiplicativity and \(2\sigma(3^{r-1})=3^r-1\),
\[
 (L-1)\sigma(m)=Lm+1,\qquad L=3^r.
\]
Apply Theorem~\ref{thm:pair} with \(K=L-1\), \(t=2\). Case~(ii) requires \(x=L\), which is composite. In case~(i), \((x+1)(y+1)\equiv-1\pmod3\), whereas each factor is \(0\) or \(-1\) modulo \(3\). Thus case~(iii) holds with \(m=x^2y\). Since \(3\nmid\sigma(n)\), we have \(3\nmid x^2+x+1\), so \(x\equiv-1\pmod3\). Now \(u=x-L>0\) is even and \(3\mid u+1\), contradicting Lemma~\ref{lem:obstruction}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:index}]
A prime power \(p^a\), \(a\ge1\), would give \(2\equiv1\pmod p\). By Lemma~\ref{lem:threeprimes} only the two-prime case remains for \(\omega(n)\le3\). In Corollary~\ref{cor:ordinary} at \(k=2\), the equation \((x-2)(y-2)=5\) gives \(x=3\), \(y=7\), and \(2x=7\) is impossible. The remaining case gives \(x=3\), \(y=3^{a+1}-2\) for \(a\ge2\). In both cases \(n=3^{r-1}(3^r-2)\) with \(r=a+1\ge2\). Conversely, when \(3^r-2\) is prime, this product has two distinct prime factors and \(2\sigma(n)=(3^r-1)^2=3n+1\).

For sharpness take Violette's example\cite{Violette} \(n=3^{16}PQR\), where
\[
 P=129140227,\quad Q=256572153302107,\quad R=225205396855537107298933866373.
\]
Appendix~\ref{sec:cert} gives the Lucas primality checks for \(P,Q,R\). Direct multiplication gives
\[
 2\sigma(n)=(3^{17}-1)(P+1)(Q+1)(R+1)=3^{17}PQR+1.
\]
Since \(3<P<Q<R\), this solution has four distinct prime divisors.
\end{proof}

\section{Bounds from primitive abundance}\label{sec:bounds}

Put \(s=\omega(n)\). For solutions of~\eqref{eq:main}, we bound all exponents in terms of \(s\) alone unless \(L=K+1\) is itself a prime divisor. In that case we bound the cofactor by removing the full power of \(L\).

\begin{theorem}\label{thm:bounds}
Let \(n>1\) satisfy~\eqref{eq:main} with \(K\ge1\) and \(0\le t\le2K\). If \(L\) is composite or \(L\nmid n\), then
\[
 n<L^{4^s-1},\qquad \Omega(n)\le4^s-2.
\]
In this case \(t=0\) gives the stronger estimates \(n<L^{4^s-2}\) and \(\Omega(n)\le4^s-3\).
If \(p=L\) is prime and \(n=p^e m\) with \(e\ge1\), \(p\nmid m\) and \(m>1\), then
\[
 (p^{e+1}-1)\sigma(m)=p^{e+1}m+t-1,
\]
and
\[
 n<p^{(e+1)4^{s-1}-1},\qquad \Omega(m)\le4^{s-1}-2.
\]
\end{theorem}

Put \(I(n)=\sigma(n)/n\). For integers \(a>b>0\), call \(n\) \emph{primitive \(a/b\)-abundant} if \(I(n)\ge a/b\) and \(I(d)<a/b\) for every proper divisor \(d\) of \(n\). Shapiro\cite{Dickson,Shapiro} characterized the rational thresholds admitting infinitely many such integers with a prescribed number of distinct prime factors. We locate the representation from his criterion among the divisors of each sufficiently large \(n\).

\begin{theorem}\label{thm:primitive}
Let \(n\) be primitive \(a/b\)-abundant with \(s=\omega(n)\). If \(an\ge(b+1)^{4^s}\), there are a divisor \(M\mid n\) with \(\gcd(M,n/M)=1\) and a nonempty set \(S\) of prime divisors of \(n/M\) such that
\[
 \frac ab=I(M)\prod_{p\in S}\frac p{p-1},\qquad
 \omega(M)+|S|<s,\qquad
 b\sigma(M)\prod_{p\in S}p<(b+1)^{2^{2s-3}}.
\]
In particular, \(\gcd(a,n)=1\) implies \(an<(b+1)^{4^s}\).
\end{theorem}

We use a weaker form of the product estimate in Lemma~1.4 of Nielsen\cite{Nielsen} and give a proof by concavity.

\begin{lemma}\label{lem:product}
Let \(0<A<B\) be integers and let \(x_i>1\) be integers indexed by a finite set \(E\). If \(\prod_{i\in E}(1-1/x_i)\le A/B\), some nonempty \(V\subseteq E\) satisfies
\[
 \prod_{i\in V}(1-1/x_i)\le A/B,\qquad
 A\prod_{i\in V}x_i<(A+1)^{2^{|V|}}.
\]
\end{lemma}

\begin{proof}
Order the \(x_i\) increasingly, allowing ties. Take the shortest initial segment with product of \(1-1/x_i\) at most \(A/B\), and denote its length by \(v\). We prove the bound for this segment by induction on \(v\). Write \(z=A+1\), \(y_i=z^{2^{i-1}}+1\). Factoring differences of squares gives
\[
 A\prod_{j=1}^i y_j=z^{2^i}-1,\qquad
 \prod_{j=1}^v(1-1/y_j)=\frac{A z^{2^v-1}}{z^{2^v}-1}>\frac Az\ge\frac AB.
\]
Suppose every partial sum of \(\log(x_j/y_j)\) up to \(v\) were nonnegative. The concave function \(f(u)=\log(1-e^{-u})\) on \(u>0\) has derivative \(1/(e^u-1)\). Its tangent at \(\log x_j\) gives
\[
 \sum_{j=1}^v\log\frac{1-1/x_j}{1-1/y_j}
 \ge\sum_{j=1}^v\frac{\log(x_j/y_j)}{x_j-1}\ge0,
\]
where the last inequality follows by summation by parts with positive nonincreasing weights. This contradicts the choice of \(v\).

Hence \(A_i=A\prod_{j=1}^i x_j<z^{2^i}-1\) for some \(1\le i\le v\). If \(i=v\) we are done, which covers \(v=1\). Otherwise the remaining \(v-i\) terms first reach the threshold \(A_i/B_i<1\) at their last term, where \(B_i=B\prod_{j=1}^i(x_j-1)\). Induction gives \(A_v<(A_i+1)^{2^{v-i}}\le z^{2^v}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:primitive}]
We adapt the choice of factors in Lemma~1.5 of Nielsen\cite{Nielsen}. Write \(p^{e_p}\parallel n\). We use each prime first through the upper bound \(p/(p-1)\) and then through the exact value
\[
 I(p^{e_p})=\frac p{p-1}(1-p^{-e_p-1}).
\]
Let \(M\) be the product of the prime powers taken exactly, \(S\) the primes still represented by upper bounds, and \(U\) the unused primes. Define
\[
 A=b\sigma(M)\prod_{p\in S}p,\qquad B=aM\prod_{p\in S}(p-1).
\]
Thus \(A/B\) compares the current product with \(a/b\). Initially \(M=1\), \(S=\emptyset\) and all primes dividing \(n\) lie in \(U\). At the end of each group of moves we maintain
\begin{equation}\label{eq:transfer}
 \min(A,B)+1\le (b+1)^{2^j},\qquad j=2\omega(M)+|S|.
\end{equation}
Initially equality holds. As long as \(U\ne\emptyset\), proceed as follows.

If \(A=B\), then \(S\ne\emptyset\) since \(M\) is a proper divisor. This gives the required representation, with \(\omega(M)+|S|=s-|U|\) and \(j=2s-2|U|-|S|\le2s-3\). The largest prime in \(S\) divides \(a\) by cross multiplication, since it divides neither \(M\) nor any \(p-1\) for \(p\in S\).

If \(A<B\), moving all of \(U\) into \(S\) would raise \(A/B\) strictly above \(bI(n)/a\ge1\). Lemma~\ref{lem:product} with \(x_p=p\) therefore gives a nonempty \(V\subseteq U\) whose transfer to \(S\) yields \(B'\le A'=A\prod_{p\in V}p<(A+1)^{2^{|V|}}\).

If \(A>B\), replacing all upper bounds by exact factors would give the index of the proper divisor \(M\prod_{p\in S}p^{e_p}\), below \(a/b\). Apply Lemma~\ref{lem:product} to \(B/A\) with \(x_p=p^{e_p+1}\). Incorporating the powers for the resulting nonempty \(V\subseteq S\) into \(M\) gives
\[
 A'\le B'=B\prod_{p\in V}\frac{p^{e_p}}{p-1}
 \le B\prod_{p\in V}p^{e_p+1}<(B+1)^{2^{|V|}}.
\]
Either move increases \(j\) by \(|V|\), so integrality preserves~\eqref{eq:transfer}. Since \(j\le2s\), we reach equality \(A=B\) or exhaust \(U\).

When \(U\) becomes empty, \(S\ne\emptyset\) and \(A/B>bI(n)/a\ge1\). Restoring all exact factors may still leave the ratio above one. Choose \(q\in S\) maximizing \(q^{e_q}\) and put
\[
 x_q=q^{e_q},\qquad x_p=p^{e_p+1}\quad(p\in S\setminus\{q\}).
\]
Multiplying \(A/B\) by all \(1-1/x_p\) now gives \(bI(n/q)/a<1\). Apply Lemma~\ref{lem:product} to \(B/A\). The chosen \(V\) must contain \(q\), since leaving its upper bound unchanged keeps the ratio strictly above \(bI(n)/a\). Write \(v=|V|\), \(w=|S|-v\). Then
\[
 aM\prod_{p\in V}p^{e_p}\le Y=B\prod_{p\in V}x_p<(B+1)^{2^v}.
\]
Each omitted power is at most \(q^{e_q}\le Y\). Since \(w+1\le2^w\) and \(j+v+w=2s\), we obtain from~\eqref{eq:transfer}
\[
 an\le Y^{w+1}<(B+1)^{2^{v+w}}\le(b+1)^{4^s}.\qedhere
\]
\end{proof}

For \(t=0\), the left side of~\eqref{eq:main} falls short of \(Ln\) by one. We can cross this threshold by increasing a single exponent. For a prime \(p\) write \(D_p(r)=\sigma(r/p^{v_p(r)})\). Multiplicativity gives
\[
 \sigma(pr)=p\sigma(r)+D_p(r).
\]
Since \(I(r)=\sum_{d\mid r}1/d\) increases under divisibility, it suffices to test primitivity on the maximal proper divisors. This is the criterion in Cohen\cite{Cohen}, Remark~1, written using \(D_q(n)=\sigma(n)/\sigma(q^{v_q(n)})\).

\begin{lemma}\label{lem:lift}
Let \(n>1\), \(a>b>0\) be integers with \(b\sigma(n)+1=an\). If \(a\) is composite or \(a\nmid n\), then \(pn\) is primitive \(a/b\)-abundant for some prime \(p\mid n\).
\end{lemma}

\begin{proof}
Choose \(p\mid n\) minimizing \(D_p(n)\) among prime divisors and write \(p^e\parallel n\). Reducing modulo \(p\) gives \(bD_p(n)\equiv-1\pmod p\). Equality \(bD_p(n)=p-1\) would give \(an=(p-1)\sigma(p^e)+1=p^{e+1}\), forcing \(a=p\) since \(a>1\) and \(p^e\parallel n\). Thus \(bD_p(n)\ge p\), so \(b\sigma(pn)=apn-p+bD_p(n)\ge apn\).

For every prime \(q\mid pn\), divisibility and minimality give \(D_q(pn)\ge D_q(n)\ge D_p(n)\). Hence
\[
 q\sigma(pn/q)=\sigma(pn)-D_q(pn)\le p\sigma(n),
\]
so \(I(pn/q)\le I(n)<a/b\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bounds}]
Suppose that \(L\) is composite or \(L\nmid n\). We first treat \(n=q^e\) for a prime \(q\) and \(t>0\). Then
\[
 t=(L-q)(1+q+\cdots+q^{e-1}),
\]
so \(q\le K\). For \(e\ge3\) the right side is at least \((K-q+1)(1+q+q^2)>2K\), impossible. Thus \(e\le2\) and \(n\le K^2<L^3\).

For \(s\ge2\) and \(t\ge1\) we have \(I(n)\ge L/K\). For each prime \(q\mid n\),
\[
 Kq\sigma(n/q)=Ln+t-1-KD_q(n)<Ln.
\]
Indeed \(D_q(n)\ge2\) since \(s\ge2\). Thus \(n\) is primitive \(L/K\)-abundant. For \(t=0\) use Lemma~\ref{lem:lift} instead. In either case we have a primitive multiple \(N\) with exactly the same prime divisors as \(n\).

Here \(N\) is composite. Each prime \(q\mid N\) is a proper divisor, so \(1+1/q<L/K\) and \(q\ge L\). The representation in Theorem~\ref{thm:primitive} would force one such \(q\) to divide \(L\), hence \(q=L\), contrary to hypothesis. Therefore \(Ln\le LN<L^{4^s}\), and \(L^{\Omega(n)}\le n\) gives \(\Omega(n)\le4^s-2\). For \(t=0\) we have \(N=pn\) with \(p\ge L\). Thus \(L^2n\le LN<L^{4^s}\), giving \(n<L^{4^s-2}\) and \(\Omega(n)\le4^s-3\).

Now let \(p=L\) and \(n=p^e m\) as in the theorem. Since \(K\sigma(p^e)=p^{e+1}-1\), multiplicativity gives the stated equation for \(m\). Its new parameter \(K'=p^{e+1}-1\) satisfies \(t\le2K<p^{e+1}\), hence \(t\le K'\), and \(K'+1\) is composite. The first case applies even if \(m\) is a prime power. It gives the bound on \(\Omega(m)\) and
\[
 n=p^e m<p^e(p^{e+1})^{4^{s-1}-1}=p^{(e+1)4^{s-1}-1}.\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:odd}
For an ordinary \(k\)-hyperperfect number \(n\) with odd \(k>1\), \(\Omega(n)\) is odd and at most \(4^s-2\). In particular, if \(s=3\), then \(\Omega(n)\le61\).
\end{corollary}

\begin{proof}
Here \(t=K=k\) and \(k+1\) is composite. Theorem~\ref{thm:bounds} applies. The identity \(n-1=k(\sigma(n)-n-1)\) excludes a prime power by reduction modulo its prime. Thus every prime divisor exceeds \(k\) by primitivity, and \(n\) is odd. Now \(k\sigma(n)=(k+1)(n+1)-2\equiv2\pmod4\). Exactly one factor \(\sigma(p^{e_p})\) is even, hence exactly one \(e_p\) is odd. For \(s=3\) this lowers the bound \(62\) to \(61\).
\end{proof}

At \(t=0\), Shnoudi's Theorem~11.8A\cite{Shn} gives \(n<(5sL)^{4^s-1}\) for an odd square \(n>1\) and even \(L\). Theorem~\ref{thm:bounds} gives \(n<L^{4^s-2}\) in that setting, since \(L\) cannot be a prime divisor of \(n\). For odd \(k>1\) and \(s=3\), Yu\cite{Yu3} proved that the first exponent is at most six or the second at most four, ordering the primes increasingly. Corollary~\ref{cor:odd} bounds the sum of all three exponents. For computational searches with a prescribed size cutoff, see Alekseyev.\cite{Ale}

\appendix
\section{Integer certificates}\label{sec:cert}

\paragraph{The finite exclusion in Theorem~\ref{thm:min}.}
For each pair counted there, use \eqref{eq:orbit} and \eqref{eq:read} with integer arithmetic. Discard the pair if one of \(X,Y\) has a proper divisor in the following list.
\begin{center}\small
\begin{tabular}{@{}l@{}}
\(3,7,11,13,17,19,23,29,31,37,43,47,53,61,71,73,79,89,97,113,\)\\
\(149,157,163,211,227,263,281,293,349,463,479,743,751,769,809,\)\\
\(1087,1129,1433,1861,1999,2333,3361,4567,4787,6037,6131,7253,\)\\
\(8737,15881,22621,38791,102199,150107,243209,9227791,4312252766177.\)
\end{tabular}
\end{center}
Here is complete pseudocode. The largest divisor in the list is needed only at \((202,1)\), where \(Y=4312252766177\cdot4918974205939\).
\begin{quote}\small
\begin{tabbing}
\quad\=\quad\=\quad\=\quad\=\kill
\textbf{for} \(j=1,\ldots,18\) with \(3\nmid j\) \textbf{do}\\
\> \(b\gets 3+(j\bmod 2)\)\\
\> \textbf{loop}\\
\>\> compute \(N,X,Y\) for \(b,j\)\\
\>\> \textbf{if} \(N>N_*\) and \(X^2Y>n_*\) \textbf{then break}\\
\>\> \textbf{if} \((b,j)\ne(216,1)\) \textbf{then}\\
\>\>\> verify \(\exists d\) in the list, \(\exists Z\in\{X,Y\}\), \(1<d<Z\) and \(Z\bmod d=0\)\\
\>\> \(b\gets b+2\)
\end{tabbing}
\end{quote}

\paragraph{The five primes.}
For each row \((p,g,D)\) below, \(D\) lists the distinct prime divisors of \(p-1\). Smaller primes below \(1024\) can be checked by trial division. For the rest, work upwards in the table. Divide \(p-1\) repeatedly by each element of \(D\), checking that each occurs and the final quotient is 1. Repeated squaring gives
\[
 g^{p-1}\equiv1\pmod p,\qquad
 g^{(p-1)/d}\not\equiv1\pmod p\quad(d\in D).
\]
Thus the order of \(g\) among the units modulo \(p\) is \(p-1\), which forces \(p\) to be prime. We use \(P,Q,R\) from Section~\ref{sec:index}.
\begin{center}\small\renewcommand{\arraystretch}{1.01}
\begin{tabular}{@{}rrl@{}}\toprule
\(p\)&\(g\)&\(D\)\\\midrule
\(1931\)&2&\(2,5,193\)\\
\(3529\)&17&\(2,3,7\)\\
\(7489\)&7&\(2,3,13\)\\
\(8059\)&3&\(2,3,17,79\)\\
\(9907\)&2&\(2,3,13,127\)\\
\(11047\)&3&\(2,3,7,263\)\\
\(11057\)&3&\(2,691\)\\
\(12211\)&2&\(2,3,5,11,37\)\\
\(32237\)&2&\(2,8059\)\\
\(486509\)&2&\(2,11,11057\)\\
\(894301\)&2&\(2,3,5,11,271\)\\
\(9713369\)&3&\(2,7,71,349\)\\
\(14029501\)&7&\(2,3,5,47,199\)\\
\(22346131\)&2&\(2,3,5,61,12211\)\\
\(67894499\)&6&\(2,7,17,83,491\)\\
\(P\)&5&\(2,3,19,107,3529\)\\
\(96396893261\)&3&\(2,5,9907,486509\)\\
\(137002507849\)&29&\(2,3,23,7489,11047\)\\
\(153174091919\)&7&\(2,53,103,14029501\)\\
\(187388817241\)&13&\(2,3,5,23,67894499\)\\
\(237311579443\)&2&\(2,3,7,73,32237\)\\
\(49835431683031\)&6&\(2,3,5,7,237311579443\)\\
\(Q\)&2&\(2,3,991,1931,22346131\)\\
\(x_*\)&41&\(2,9713369,49835431683031\)\\
\(y_*\)&3&\(2,3,137,96396893261,187388817241\)\\
\(R\)&2&\(2,3,894301,137002507849,153174091919\)\\
\bottomrule\end{tabular}\end{center}

\newpage
\section{Formal proofs}\label{sec:lean}

The \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/tree/2a33048690aceed1d31bcb032f69c4645cc0fa2a}{companion repository} pins Lean~4.36.0 and Mathlib. Run \texttt{lake build Paper} and then \texttt{lake env lean Audit.lean}. The audit covers 247 theorem and lemma declarations. Their only axiom dependencies are drawn from \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The index links to the original Goldbach sources and the supplementary proofs. In natural-number statements we move negative constants across the equality.
\begin{center}
\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Subject & Lean proof \\ \midrule
\ref{thm:pair} & Two prime divisors & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L448-L484}{statement} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L331-L417}{one repeat} \\
\ref{lem:short} & Short geometric sums & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L55-L90}{bounds} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L282-L304}{exponents} \\
\ref{lem:square} & The square obstruction & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L94-L120}{upper} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L122-L140}{lower} \\
\ref{cor:ordinary} & Ordinary indices & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/fb171bfdaa349a00f428e1d3f7ce2d2483b656aa/lean/Conjectures/MathEncyclopedia/HyperperfectTwoPrimes.lean#L360-L393}{cases} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/fb171bfdaa349a00f428e1d3f7ce2d2483b656aa/lean/Conjectures/MathEncyclopedia/HyperperfectTwoPrimes.lean#L395-L401}{equivalence} \\
\ref{cor:reduce} & Other offsets & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L579-L597}{parity} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L600-L632}{successor} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L635-L693}{next} \\
\ref{thm:min} & Least prime point & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/fc706ed79da91cd754574acb9e9ae0b4d7a1ceea/lean/Conjectures/PaperProblems/SquarefreeLaw.lean#L74-L78}{point} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/MinLevel.lean#L154-L190}{minima} \\
\ref{lem:descent} & Two reflections & \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Reflection.lean#L12-L29}{sign} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Reflection.lean#L33-L60}{step} \\
\ref{thm:orbit} & Vieta orbits & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L632-L671}{descent} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L730-L818}{filters} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/b5ffa9864396533b86de84472b29b36eaa96a9d5/lean/Conjectures/PaperProblems/AffineDivisorPairs.lean#L960-L995}{uniqueness} \\
\ref{lem:nothree} & Case with no factor 3 & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L770-L830}{bounds} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L911-L954}{exclusion} \\
\ref{lem:obstruction} & Residue cycle & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L1011-L1080}{cycle} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L1082-L1173}{obstruction} \\
\ref{lem:threeprimes} & Three-prime exclusion & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L1197-L1248}{reduction} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L1284-L1298}{exclusion} \\
\ref{thm:index} & Sharp support & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/7dbc5be7b96c34b59292bbfca66cc37f44285ab8/lean/Conjectures/MathEncyclopedia/HyperperfectThreePrimes.lean#L1363-L1386}{family} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Sharpness.lean#L73-L87}{sharpness} \\
\ref{thm:bounds} & Uniform estimates & \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Threshold.lean#L156-L219}{base} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Threshold.lean#L223-L254}{peel} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Threshold.lean#L258-L311}{all} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Threshold.lean#L314-L351}{deficit} \\
\ref{thm:primitive} & Rational abundance & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f153c2b28960f976c6ccaf5621b5078c425b7143/lean/Conjectures/PaperProblems/PrimitiveAbundance.lean#L546-L616}{last step} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f153c2b28960f976c6ccaf5621b5078c425b7143/lean/Conjectures/PaperProblems/PrimitiveAbundance.lean#L651-L746}{alternative} \\
\ref{lem:product} & Product selection & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f153c2b28960f976c6ccaf5621b5078c425b7143/lean/Conjectures/PaperProblems/PrimitiveAbundance.lean#L25-L111}{estimate} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f153c2b28960f976c6ccaf5621b5078c425b7143/lean/Conjectures/PaperProblems/PrimitiveAbundance.lean#L113-L160}{selection} \\
\ref{lem:lift} & One-unit deficit & \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Threshold.lean#L77-L108}{crossing} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Threshold.lean#L111-L135}{lift} \\
\ref{cor:odd} & Odd indices & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f153c2b28960f976c6ccaf5621b5078c425b7143/lean/Conjectures/PaperProblems/PrimitiveAbundance.lean#L853-L861}{size} \enspace \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f153c2b28960f976c6ccaf5621b5078c425b7143/lean/Conjectures/PaperProblems/PrimitiveAbundance.lean#L895-L931}{parity} \\
\ref{sec:cert} & Integer certificates & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/fc706ed79da91cd754574acb9e9ae0b4d7a1ceea/lean/Conjectures/PaperProblems/SquarefreeLaw.lean#L27-L45}{two primes} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/Sharpness.lean#L11-L31}{three primes} \enspace \href{https://github.com/CARL-JOSEPH-LEE/affine-divisor-sums/blob/2a33048690aceed1d31bcb032f69c4645cc0fa2a/Paper/MinLevel.lean#L88-L151}{divisors} \\
\bottomrule
\end{tabular}
\end{center}
The primality proofs use explicit Lucas witnesses. For Theorem~\ref{thm:min} the kernel checks a signed divisor for each rejected pair together with each stopping inequality.

\paragraph{Acknowledgments.}
The author thanks \href{https://www.goldbach.tech/}{Our Goldbach Community} for its open problem collection and proof verification infrastructure. The computations of D.~Johnson and A.~Violette and the explicit formulation by I.~A.~N.~Shnoudi helped separate the questions addressed here.

\paragraph{Use of AI.}
OpenAI Codex carried out most of the mathematical exploration, formalization, drafting and revision. Additional AI agents reviewed the arguments and exposition. The author checked and understood parts of the work. The Lean checks concern the stated formal propositions and do not establish historical priority.

\end{document}